\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\newcommand{\prf}[1]{See \hyperref[#1]{Section~\ref*{#1}} for the proof.}
\tikzset{basic/.style={rounded corners,draw,text width=37mm,align=center,inner sep=4pt,font=\small},
result/.style={basic,thick,fill=gray!10},ext/.style={basic,dashed,draw=citeblue},assume/.style={basic,densely dotted,very thick},arr/.style={-{Stealth[length=2.2mm]},semithick}}

\title[Hankel determinants]{Hankel determinants of Catalan and trinomial transforms}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Hankel determinants of Catalan and trinomial transforms},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Cart}{\mathcal C}
\begin{abstract}
We determine the possible residues modulo eight of a Hankel determinant formed from a squared binomial transform of Catalan numbers. We evaluate the determinant of prime order modulo the prime squared in both prime classes modulo three. A companion determinant vanishes to second order at every prime greater than three. The proof uses a binary coefficient calculation, a divided Frobenius difference for a plane cubic and a norm identity for a modular function of level six. At level nine we use the same identity to evaluate a prime-order determinant of a signed trinomial transform modulo the prime squared.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Put $C_k=\binom{2k}k/(k+1)$ and
\[
 h_n=\sum_{k=0}^n\binom nk^2 C_k,\qquad
 a_n=\sum_{k=0}^n\binom nk^2 kC_k,\qquad
 H(n)=\det(h_{i+j})_{0\le i,j\le n}.
\]
As $k C_k=\binom{2k}{k+1}$, these are the two sequences in Z.-W.~Sun's Conjecture 80 \cite[pp.~67--68]{sun}. The order of $H(n)$ is $n+1$. We separate the restriction at two from the prime-order congruences. The latter use the same cubic with two different ranks of the reduced matrix.
\begin{introtheorem}\label{A}
For every $n\ge0$, $H(n)>0$ and $H(n)\bmod 8$ belongs to $\{1,3,5\}$. In fact $H(n)\equiv3\bmod8$ exactly when $n\equiv1\bmod4$.
\end{introtheorem}
\prf{two}
\begin{introtheorem}\label{B}
Let $p>3$ be prime and $\epsilon=(-1)^{(p-1)/2}$. Then
\[
 \det(a_{i+j})_{0\le i,j<p}\equiv0\pmod{p^2}.
\]
If $p\equiv2\bmod3$, then
\[
 H(p-1)\equiv -3p\epsilon\binom{(p+1)/2}{(p+1)/6}^{-1}\pmod{p^2}.
\]
If $p=x^2+3y^2$ with $x\equiv1\bmod3$, then
$H(p-1)\equiv2x\epsilon\bmod p$.
\end{introtheorem}
\prf{rank}
\begin{introtheorem}\label{C}
If $p>3$ is prime and $p=x^2+3y^2$ with $x\equiv1\bmod3$, then
\[
 H(p-1)\equiv(-1)^{(p-1)/2}\left(2x-\frac{p}{2x}\right)\pmod{p^2}.
\]
\end{introtheorem}
\prf{norm86} The proof uses the modular parameter of Section~\ref{split} and the lift of Section~\ref{lift86}. It identifies a degree-$p$ norm with the reversed moment determinant. These three theorems cover Conjecture~80 in full. We make no priority claim for individual reductions.
The same construction at level nine treats the signed trinomial transform of Sun's Conjecture~81 \cite[p.~68]{sun}. Define
\[
 \alpha_j=\frac{(3j)!}{(j!)^3},\qquad
 w_n=\sum_{3j\le n}(-1)^j3^{n-3j}\binom n{3j}\alpha_j,\qquad
 W(n)=\det(w_{i+j})_{0\le i,j\le n}.
\]
\begin{introtheorem}\label{D}
For $n\equiv0,2\bmod3$, the integer $(-1)^{\lfloor(n+1)/3\rfloor}W(n)/6^n$ is positive and odd. For $n\equiv1\bmod3$ one has $W(n)=0$. If $p=3h+1$ is prime, $4p=x^2+27y^2$ and $x\equiv1\bmod3$, then
\[
 (-1)^{(p-1)/2}W(p-1)\equiv\binom{2h}h\equiv p/x-x\pmod{p^2}.
\]
\end{introtheorem}
\prf{sun81} For the zero class Sun credits C.~Krattenthaler \cite[Remark~3.16]{sun14}. The Trure Turing project \cite{trure86} records the positivity and parity argument. We include that argument to exhibit the moment sequence used in the prime-order congruence.

\begin{center}
\begin{tikzpicture}[node distance=6mm and 9mm]
\node[basic] (m) {Shifted moments\\Section~\ref{mom}};
\node[basic,right=of m] (c) {Binary sections\\Section~\ref{two}};
\node[result,right=of c] (a) {Theorem~\ref{A}};
\node[basic,below=of m] (j) {Divided difference\\Section~\ref{change}};
\node[basic,right=of j] (f) {Diagonal cubic\\Section~\ref{diag}};
\node[result,right=of f] (b) {Theorem~\ref{B}};
\node[basic,below=of j] (e) {Modular coordinate\\Section~\ref{split}};
\node[basic,right=of e] (l) {Lift through two digits\\Section~\ref{lift86}};
\node[result,right=of l] (z) {Theorem~\ref{C}};
\node[basic,below=of e] (n9) {Level nine\\Section~\ref{sun81}};
\node[basic,right=of n9] (s9) {Trinomial moments\\and norm};
\node[result,right=of s9] (d9) {Theorem~\ref{D}};
\draw[arr](n9)--(s9);\draw[arr](l)--(s9);\draw[arr](s9)--(d9);
\draw[arr](e)--(l);\draw[arr](l)--(z);\draw[arr](f)--(l);\draw[arr](b)--(z);
\draw[arr](m)--(c);\draw[arr](c)--(a);\draw[arr](m)--(j);
\draw[arr](j)--(f);\draw[arr](f)--(b);
\end{tikzpicture}
\end{center}
\section{Shifted moments}\label{mom}
Let $\CT$ take the constant term in all Laurent variables displayed. Set
\[
 Q=u+uy+y+u^{-1}+(uy)^{-1}+y^{-1},\qquad b_j=\CT Q^j.
\]
Changing from $X^i$ to $(X-3)^i$ on both sides preserves a moment determinant since the basis change is unit triangular. The new moments for $h$ and $a$ are
\begin{equation}\label{eq:mom}
 h'_j=b_j-b_{j+1}/6,\qquad a'_j=b_{j+1}/6 .
\end{equation}
Indeed the constant term in $v$ of $(1+v)^n(1+(2+y+y^{-1})/v)^n$ gives the squared binomial transform of $(2+y+y^{-1})^k$. The constant terms with multipliers $1,y$ on these powers are $\binom{2k}k,\binom{2k}{k+1}$. Substituting $v=(1+y)u$ preserves the first constant term over $\mathbb Q(y)$ and the new base is $3+Q$. The map $(i,j)\mapsto(i-j,i)$ cycles the exponents of $Q$, so $\CT yQ^j=b_{j+1}/6$.

\section{A finite calculation for every order}\label{two}
The $C_k$ are moments of $\sqrt{(4-x)/x}/(2\pi)$ on $(0,4)$ by the beta integral. For an independent uniform angle $\theta$, the moments of $|1+\sqrt{x}e^{i\theta}|^2$ are $h_n$ by expansion. Its law has infinite support, so every nonzero real polynomial has strictly positive squared norm. This proves positivity of the Gram determinants.

Define monic polynomials $P_i$ and moments $m_i$ by
\[
 \sum_{i\ge0}P_i(X)t^i=\frac{1+t}{1-Xt+t^2},
 \qquad m_i=\CT(1-y)P_i(Q).
\]
At $X=z+1/z$, $P_i$ becomes $\sum_{j=-i}^i z^j$. Counting pairs of exponents proves $P_iP_j=\sum_{k=|i-j|}^{i+j}P_k$. A second unit triangular change gives $H(n)=\det(G_{ij})_{0\le i,j\le n}$ with $G_{ij}=\sum_{k=|i-j|}^{i+j}m_k$.
\begin{lemma}\label{bits}
One has $m_0=1$, $m_i\equiv0\bmod2$ for $i>0$ and
\[
 G_{ii}\equiv (1,3,7,5,1,7,3,5)_{i\bmod8}\pmod8,
 \qquad m_{8i+1}+m_{8i-3}\equiv2\pmod4\quad(i\ge1).
\]
The tuple is indexed from zero.
\end{lemma}
\begin{proof}
Put $D=(1-t)(1-Qt+t^2)$, $L=(1-y)(1+t)D^3$, $M=(1-t)L$ and $E=(1+t^4)M$.
After division by $D^4$ and extraction in $u,y$, these numerators give the prefix sums of $m$, the sequence $m$, and $m_j+m_{j-4}$ with negative indices interpreted as zero. Let $\Lambda_e$ retain monomials $t^{2a+e}u^{2b}y^{2c}$ and replace them by $t^a u^b y^c$, $e=0,1$. Since $D^8\equiv D(t^2,u^2,y^2)^4\bmod8$ by repeated squaring, the operation on a numerator $N$ is
\[
 S_eN=\operatorname{fold}\big(\Lambda_e(ND^4)\big).
\]
Here $\operatorname{fold}$ moves a spatial exponent to the lexicographically least of the six rotations $(i,j)\mapsto(i-j,i)$ and their interchanges, adding coefficients. These integral invertible maps preserve $D$ and commute with the sections, so this move preserves all future constant terms. The output is $[t^0u^0y^0]N$ since $D(0)=1$.

Each row gives state, output, and successors for bits zero and one. The initial states are $\operatorname{fold}(M)$ modulo two, $S_0 L$ modulo eight and $S_0S_0S_1 E$ modulo four. Products act from the right.
\[
\begin{array}{c|ccc}
 &o&0&1\\\hline
0&1&1&2\\1&1&1&3\\2&0&3&2\\3&0&3&3
\end{array}\qquad
\begin{array}{c|ccc}
 &o&0&1\\\hline
0&1&1&2\\1&1&3&4\\2&3&5&6\\3&1&3&3\\4&7&7&8\\
5&3&8&7\\6&5&6&6\\7&7&7&7\\8&3&8&8
\end{array}\qquad
\begin{array}{c|ccc}
 &o&0&1\\\hline
0&0&0&1\\1&2&1&1
\end{array}
\]
Here are precise instructions for checking the tables. Start a list with state zero. Visit states in list order and bits in order $0,1$. For each monomial of the state and each monomial of $D^4$, add their exponent vectors. Discard sums of parity different from $(e,0,0)$. Subtract this parity vector, halve and fold. Accumulate the products of coefficients modulo the indicated modulus, deleting zeros. Use the index of the resulting polynomial if present and append it otherwise. This specifies the finite checks including equality of the successors, with respectively $8,18,4$ transitions. Reading bits from the least significant end proves the assertions. In particular the third table has output zero only at index zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Write $d_i=G_{ii}$. The off-diagonal entries are even. Only the identity and single transpositions can contribute modulo eight, so
\[
 H(n)\equiv\prod_{i=0}^n d_i-4\sum_{0\le i<j\le n}G_{ij}/2\pmod8.
\]
Indeed the other diagonal factors are odd and $z^2\equiv z\bmod2$. The product modulo four is three only at $n\equiv1\bmod4$, and one otherwise. For $j>0$,
\[
 \sum_{i<j}G_{ij}=\sum_{k=1}^{2j-1}\min(k,2j-k)m_k
 \equiv\sum_{\substack{1\le k<2j\\k\ {\rm odd}}}m_k\pmod4.
\]
When $n=4a+1$, the summand $m_{2l+1}$ occurs $n-l$ times, so only even $l$ matter. This gives $m_1+\sum_{i=1}^a(m_{8i-3}+m_{8i+1})\equiv2a\bmod4$ by the last table. The diagonal product is $3+4a\bmod8$ by the middle table. Thus the determinant is three modulo eight in this class.
\end{proof}
\section{A divided Frobenius difference for cubics}\label{change}
Use variables $\mathbf X=(X,Y,Z)^t$ and $R=XYZ$. Work over the localization at a prime above $p>3$ of the Eisenstein integers, adjoining an indeterminate $t$. Let $\sigma$ send a primitive third root $\omega$ to $\omega^p$ and $t$ to $t^p$, and act trivially on rational numbers. It lifts the $p$th power on coefficients. Write $\mathbf X^{[p]}=(X^p,Y^p,Z^p)^t$. The linear section operator $\Cart$ kills a monomial unless its three exponents are all $p-1$ modulo $p$. In the remaining case it sends $R^{p-1}(\mathbf X^{[p]})^\nu$ to $\mathbf X^\nu$. Thus $\Cart(g(\mathbf X^{[p]})f)=g(\mathbf X)\Cart(f)$.

For a homogeneous cubic $P$ define, in the residue ring,
\[
 K(P)=\Cart\left(P^{p-1}
 \frac{P^p-P^\sigma(\mathbf X^{[p]})}{p}\right)\bmod p.
\]
The numerator is divisible by $p$ coefficientwise. The output is cubic. We use its class modulo $J(P^\sigma)$, the ideal generated by the three partial derivatives in the spatial variables. This ideal contains $P^\sigma$ by Euler's identity.
\begin{lemma}\label{cov}
For an invertible constant matrix $A$ integral with unit determinant and $P(\mathbf X)=F(A\mathbf X)$,
\[
 K(P)\equiv(\det A)^{p-1}K(F)(A^\sigma\mathbf X)\pmod{J(P^\sigma)}
\]
in characteristic $p$.
\end{lemma}
\begin{proof}
First, in characteristic $p$ one has
\[
 \Cart(f(A\mathbf X))=(\det A)^{p-1}(\Cart f)(A^\sigma\mathbf X).
\]
Factor out all powers in $\mathbf X^{[p]}$ from each monomial. Of the remaining monomials of partial degrees at most $p-1$, only $R^{p-1}$ has the required total degree. Its transformed middle coefficient is $(\det A)^{p-1}$ by checking a scaling, a permutation and an elementary shear. Multiplication of the factors follows also by working in the top degree of the quotient by $(X^p,Y^p,Z^p)$, preserved by every linear substitution.

Write $(A\mathbf X)^{[p]}=A^\sigma\mathbf X^{[p]}+p\mathbf h$. After substitution of the divided difference for $F$, the additional term for $P$, before the section and modulo $p$, is
\[
 P^{p-1}\sum_i h_i(\partial_i F^\sigma)(A^\sigma\mathbf X^{[p]}).
\]
Each derivative passes through the section, becoming $(\partial_i F^\sigma)(A^\sigma\mathbf X)$. These derivatives generate $J(P^\sigma)$ by the chain rule. This proves the formula.
\end{proof}
The point of the division before changing coordinates is that the error of the change is then a gradient term. Changing variables directly in a middle coefficient modulo $p^2$ need not preserve it.

\section{The diagonal cubic and its first variation}\label{diag}
Take $u=X/Y$, $y=Y/Z$ and put $P_t=R(Q-t)$. Define
\[
 S=X+Y+Z,\quad U=X+\omega Y+\omega^2 Z,\quad V=X+\omega^2 Y+\omega Z .
\]
Let $A$ be their matrix. Direct expansion gives
\[
 P_t=F_t(S,U,V)=\frac{2S^3-U^3-V^3}{9}
      -\frac{t}{27}(S^3+U^3+V^3-3SUV).
\]
In particular $R=(S^3+U^3+V^3-3SUV)/27$. Modulo $p$, $A^\sigma$ is $A$ or the interchange of its last two rows according as $p\equiv1$ or $2\bmod3$. Consequently $(\det A)^{p-1}$ is $1$ or $-1$, respectively. We shall take the constant and linear coefficients in $t$. Since $\sigma(t)=t^p$, the ideal on the right of Lemma~\ref{cov} becomes $(S^2,U^2,V^2)$ in these degrees.

\begin{proposition}\label{coef}
For split primes $p\equiv1\bmod3$ one has $b_{2p-1}\equiv0\bmod p^2$. For $p\equiv2\bmod3$, put $r=(p+1)/6$, $L=\binom{3r}r$. Then
\begin{align*}
 b_{p-1}&\equiv0\pmod p,\qquad b_{p-2}\not\equiv0\pmod p,\\
 b_{2p-1}&\equiv9p/L\pmod{p^2},\qquad
 b_{2p-2}\equiv-3p/(2L)\pmod{p^2}.
\end{align*}
\end{proposition}
\begin{proof}
For $0\le j<p$, $b_{p+j}\equiv0\bmod p$ since no exponent of $Q^j$ can cancel a vertex of $Q(u^p,y^p)$. The coefficient of $R^{p-1}$ in $P_t^{p-1}$ is $\CT(Q-t)^{p-1}$. In the inert case the diagonal cubic cannot contribute at $t=0$ since $3\nmid p-1$. In degree one only the term $tSUV/9$ contributes in the diagonal coordinates. With $l=(p-2)/3$ its coefficient after the change of variables is
\[
 b_{p-2}\equiv \frac{(p-2)!}{9(l!)^3}\left(\frac2{729}\right)^l\not\equiv0\pmod p .
\]
Here the sign from the matrix cancels $p-1$, and the coefficient on the original side is $-(p-1)b_{p-2}$.
To compute $K(P_t)$, work through degree one in $t$. In $\Cart(P_t^{2p-1})$ every exponent before extraction is at most $4p-2$, so no output exponent exceeds two. Symmetry therefore gives a multiple of $R$ and a multiple of $P_0=\sum_{\rm sym}X^2Y$. The subtracted term in the definition of $K$ is $P_0\Cart(P_t^{p-1})$ in these degrees. Since the latter subtraction is made before division, the divided polynomial is still a combination of $R$ and $P_0$. In the quotient $P_0$ dies and $R$ becomes $-SUV/9$. Hence
\[
 K(P_t)=-\frac{SUV}{9}\,
 \frac{b_{2p-1}-(2p-1)t b_{2p-2}}p
 \quad\bmod (p,t^2,S^2,U^2,V^2).
\]
On the diagonal side only the coefficient of $SUV$ survives, and the subtracted term has zero such coefficient. For split primes the exponents $2p-1$ are not multiples of three, proving the first assertion by comparison at $t=0$.

For inert primes put $m=(2p-1)/3=4r-1$. The coefficient from the diagonal side, before multiplying by the determinant factor, is
\[
 \frac{(2p-1)!}{p(m!)^3}
 \left[\left(\frac29-\frac t{27}\right)
       \left(-\frac19-\frac t{27}\right)^2\right]^m
 \equiv c(1-t/6)\pmod{p,t^2},
 \quad c=\frac{(2p-1)!}{p(m!)^3}\left(\frac2{729}\right)^m .
\]
The mixed term with $SUV$ cannot occur once, by reduction of the exponents modulo three. The relative linear coefficient is $m/2\equiv-1/6$. Lemma~\ref{cov} gives $b_{2p-1}/p\equiv9c$ and $b_{2p-2}/p\equiv-3c/2$.

We verify $cL=1$ in the residue field. By Wilson's theorem $(2p-1)!/p\equiv1$, $m!\,(2r-1)!\equiv1$, and $3^{6m}\equiv9$. Put $f=(2r-1)!$, $g=(3r-1)!$. Then
\[
 c=2^{4r-1}f^3/9,\qquad
 L=\frac32\binom{3r-1}r=\frac32\,(-1)^r\frac{2r f}{4^r(r!)^2}.
\]
Indeed $3r-1\equiv-1/2$. Comparing the two evaluations of the binomial coefficient yields
\[ f^2=(-1)^r4^r g r!/(2r).\] Reflection gives $g^2=(-1)^r$. Substitution yields $cL=2^{6r}/(24r)=1$, since $6r=p+1$. This includes $p=5$.
\end{proof}

\section{Ranks and trace}\label{rank}
\begin{proof}[Proof of Theorem~\ref{B}]
By \eqref{eq:mom}, the final row and column for the shifted $a$ matrix vanish modulo $p$. Their intersection is $b_{2p-1}/6$. At a split prime this vanishes modulo $p^2$ by Proposition~\ref{coef}. Every permutation missing that intersection contains two factors divisible by $p$. At an inert prime the last two rows already vanish modulo $p$ since $b_{p-1}\equiv0$.

For $h$ at inert primes the last row and column vanish modulo $p$. The leading minor of order $p-1$ has anti-diagonal $b_{p-2}\bmod p$ and zeros beyond it. Its determinant is $\epsilon b_{p-2}^{p-1}=\epsilon$ in the field. Thus
\[
 H(p-1)\equiv\epsilon(b_{2p-2}-b_{2p-1}/6)\equiv-3p\epsilon/L\pmod{p^2}.
\]
At a split prime $p=6k+1$ the full reversed matrix is triangular modulo $p$ and its diagonal is $B=b_{p-1}$. The diagonal cubic gives
\[
 B\equiv \frac{(p-1)!}{(2k)!^3}(2/729)^{2k}
 \equiv 2^{2k}\binom{4k}{2k}\equiv\binom{3k}k\pmod p.
\]
For the last step use $\binom{4k}{2k}=4^{2k}\binom{2k-1/2}{2k}$ and $2k-1/2\equiv-k-1$. Thus $H(p-1)\equiv\epsilon B$.

For completeness we fix the sign of the representation. Let $\chi,\psi$ be quadratic and cubic characters on $\Fp$, extended by zero. Then
\[
 T=-\sum_z\chi(1+z^3)=-J-\bar J,\qquad
 J=\sum_t\psi(t)\chi(1-t),
\]
by counting preimages of $-z^3$. Summation of $(1+z^3)^{3k}$ gives $T\equiv\binom{3k}k$. To see $J\bar J=p$, write the two indices as $sv,v$ with $v\ne0$. The inner sum of $\chi((1-sv)(1-v))$ is $p-2$ at $s=1$ and $-1-\chi(s)$ for $s\ne0,1$, by completing the square and counting $(z-w)(z+w)=d\ne0$. Summing against $\psi(s)$ gives $p$. The three roots of $1+z^3$ give even $T$, and grouping nonzero $z$ in triples gives $T\equiv-1\bmod3$. Hence $-J=x+y\sqrt{-3}$ with integral coordinates and $x\equiv1\bmod3$. This determines $x$ uniquely. Indeed the Eisenstein integers are norm Euclidean by rounding to a nearest lattice point. The two prime factors are conjugate and, since $x,y$ have opposite parity, only the units $\pm1$ preserve integral coordinates. Therefore $T=2x$, as required.
\end{proof}
\section{A modular coordinate for the split determinant}\label{split}
We prove Theorem~\ref{C} by representing the determinant as a norm on a degree-$p$ extension. The choice of lift of Frobenius is crucial. The determinant is sensitive to the first correction of the lift. The function being normed contributes only its first digit in this specialization. From now on $R$ denotes a Laurent series, distinct from the monomial $XYZ$ above.

Write $z$ for the spectral variable, $\delta=q\,d/dq$, and
\[
 A(z)=(z-6)(z+2)(z+3),\qquad
 R(z)=\sum_{j\ge0}b_j z^{-1-j},\qquad
 \mathcal L f=(A f')'+zf .
\]
Here a prime denotes differentiation in $z$. We first check $\mathcal LR=0$. The choice $u=X$, $y=Y$ gives $Q+2=(1+X)(1+Y)(1+1/(XY))$, so $\CT(Q+2)^m=f_m=\sum_k\binom mk^3$. These numbers satisfy
\[
 m^2f_m=(7m^2-7m+2)f_{m-1}+8(m-1)^2 f_{m-2}\qquad(m\ge2).
\]
Indeed set $P(k)=4k^3+(6m-18)k^2+(3m^2-15m+24)k+m^3-4m^2+9m-10$. The forward difference in $k$ of $k^3P(k)\binom mk^3$ equals
\[
 \binom mk^3\big(m^5(m-1)-(7m^2-7m+2)(m-1)k^3-8k^3(k-1)^3\big).
\]
Sum over $0\le k\le m$ and divide by $m^3(m-1)$. Since $R=\sum_m f_m(z+2)^{-1-m}$ and $A=(z+2)((z+2)-8)((z+2)+1)$, substitution gives the differential equation, including $f_0=1,f_1=2$.

For $q=e^{2\pi i\tau}$ and $\eta$ the Dedekind eta function write
$[a,b,c,d]=\eta(\tau)^a\eta(2\tau)^b\eta(3\tau)^c\eta(6\tau)^d$.
Define $Z(q)$ and $M(q)$ by
\[
 Z-6=[5,-1,1,-5],\qquad M=[1,-2,-3,6].
\]
Then
\begin{equation}\label{eta86}
 Z+3=[-4,8,4,-8],\qquad Z+2=[-3,3,9,-9],\qquad
 \delta Z=-A(Z)M^2,\quad R(Z)=M.
\end{equation}
Here are details of the modular verification. The eta-quotient criterion and cusp order formula \cite[Theorems 1.64--1.65]{Ono86} apply on $\Gamma_0(6)$. For the four cusps of denominators $1,2,3,6$, the order vector is the exponent column multiplied on the left by
\[
 \frac{1}{24}\begin{pmatrix}
 6&3&2&1\\3&6&1&2\\2&1&6&3\\1&2&3&6
 \end{pmatrix}.
\]
Indeed the cusps are classified by the greatest common divisor of the denominator with $6$ since $6$ is squarefree. The three weight-zero quotients have trivial character and one simple pole at infinity, with a simple zero at the respective finite cusp. Their differences are constant and the first terms $q^{-1}-5,q^{-1}+4,q^{-1}+3$ give the first two identities. The single simple pole makes $Z$ a coordinate on the compact modular curve. The form $M$ has weight one and quadratic character, a simple zero at infinity, and no other zero. Thus $\delta Z/(A(Z)M^2)$ has no pole, including at the finite cusps where the derivative vanishes. Its leading term is $-1$.

It follows that $(A M')'/M=-\delta^2(1/M)/(A M^3)$ with $z=Z$. The latter function has weight zero, since differentiating the weight $-1$ transformation twice gives weight three with the same character. This identity with the weight action holds for a cusp scaling matrix as well. At each finite cusp $1/M$ in that coordinate has a regular expansion, so its second derivative in the logarithmic cusp coordinate has zero constant term. This cancels the simple zero of $A$. At infinity $Z=q^{-1}+1+O(q)$ and $M=q-q^2+O(q^3)$ show that the quotient equals $-Z+O(q)$. Hence $\mathcal LM=0$. The normalized Laurent solution $z^{-1}+O(z^{-2})$ is unique by the recurrence just proved. This gives $M=R(Z)$.

\section{The lift through two digits}\label{lift86}
Assume $p\equiv1\bmod3$, so $p\ge7$. Write $Q_p=Q(u^p,y^p)$ and $T=(Q^p-Q_p)/p$. Let $\Lambda$ retain Laurent exponents in both variables divisible by $p$ and divide them by $p$. For $0\le j<p$,
\[
 \Lambda(Q^j)=b_j,\qquad \Lambda(Q^jT)=e_j+c_jQ,\qquad
 e_j=b_{p+j}/p .
\]
The support of $Q^jT$ lies in the hexagon $\max(|i|,|k|,|i-k|)\le p+j<2p$. After the section only the origin and six vertices remain, with equal coefficients on the vertices. Also $c_0=0$. Define
\[
 F=\sum_{j<p}b_j z^{p-1-j},\quad U=\sum_{j<p}e_j z^{p-1-j},
 \quad V=\sum_{j<p} c_j z^{p-1-j},\quad
 H_0=F-pV,\quad G=-U-z^p V .
\]
All sums here start at zero. In particular $\deg G\le2p-2$ and $G(0)=0\bmod p$ by Proposition~\ref{coef}. Expansion of $Q^{np+j}$ using $Q_p+pT$ gives
\[
 b_{np+j}\equiv b_j b_n+pn(e_j b_{n-1}+c_j b_n)\pmod{p^2}
\]
with the last term omitted at $n=0$. Therefore
\begin{equation}\label{twodig86}
 R(z)\equiv H_0(z)R(z^p)+pG(z)R'(z^p)\pmod{p^2}.
\end{equation}
Here $R'(z^p)$ means evaluation of the derivative. In particular $\mathcal LF=0\bmod p$. The roots of $F$ are simple and disjoint from the zeros of $A$ modulo $p$. Indeed a zero of multiplicity $m$ has $1\le m<p$. The initial coefficient in the differential equation contains the nonzero factor $m(m-1)A$ if $m>1$ away from a cusp, or $m^2A'$ at a cusp.

\begin{lemma}\label{liftlemma86}
As Laurent series at infinity with $z=Z(q)$,
\[
 Z(q^p)\equiv z^p+pG(z)/F(z),\qquad
 M(q)/M(q^p)\equiv H_0(z)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
We first compute a differential invariant over $\Fp$. Applying $\mathcal L$ to \eqref{twodig86}, dividing by $p$ and reducing gives
\[
 \frac{\mathcal LH_0}p\,R(z^p)+B(z)R'(z^p)=0,\qquad
 B=\mathcal LG+z^{p-1}(2AF'+A'F)-z^{p-2}AF .
\]
Since $R'/R=F'/F$ in characteristic $p$, the polynomial $F(z^p)$ divides $B$ by simplicity. But $\deg B\le2p-1<p(p-1)$, so $B=0$. It follows by differentiation that
\[
 A\big(G'F-GF'+z^{p-1}F^2\big)=A(z^p).
\]
Indeed the derivative of the left hand side is $FB-G\mathcal LF=0$. It is monic of degree $3p$ and vanishes at the three roots of $A$. Consequently, for $C=G/F$,
\begin{equation}\label{diff86}
 z^{p-1}+C'=\frac{A(z^p)}{A(z)F(z)^2}.
\end{equation}

To compare this with the canonical lift, put $C_0=(Z(q^p)-z^p)/p\bmod p$, initially a Laurent series. We show it is rational with at most simple poles. Let $\zeta$ be a primitive $p$th root of unity and form
\[
 \Phi(z,Y)=(Y-Z(q^p))\prod_{i=0}^{p-1}(Y-Z(\zeta^i q^{1/p})).
\]
This polynomial belongs to $\mathbb Z[z,Y]$. Indeed the substitutions are represented by the matrices $\operatorname{diag}(p,1)$ and $\left(\begin{smallmatrix}1&i\\0&p\end{smallmatrix}\right)$. Right multiplication by $\Gamma_0(6)$ permutes them up to left multiplication by that group. The kernels modulo $p$ give all lines and two matrices of determinant $p$ with the same kernel differ by an integral left factor of determinant one, upper triangular modulo six. Every substitution preserves the cusp class, since it preserves the greatest common divisor of the reduced denominator with six. Thus the coefficients have poles only at infinity and are polynomials in $z$. Their expansions in $q$ are integral by symmetry in the $p$ branches and Galois invariance. Removing leading powers of the monic Laurent series $Z$ gives integral polynomial coefficients.

Modulo $p$ the relation becomes $\Phi(z,Y)=(Y-z^p)(Y^p-z)$ by reducing at a prime above $p$. Put $N(z)=\Phi(z,z^p)/p$ over the integers. Taylor expansion now gives $C_0=-N(z)/(z^{p^2}-z)$ over $\Fp$. The denominator is squarefree. Differentiating $Z(q^p)$ by \eqref{eta86} and using $M(q)/M(q^p)\equiv F(z)\bmod p$ gives \eqref{diff86} also for $C_0$. Thus $C_0-C$ has zero derivative. Its finite poles are at most simple and its pole at infinity has order less than $p$ by the leading terms. It is therefore constant.

At $z=6$ all branches specialize to $6$, so $\Phi(6,Y)=(Y-6)^{p+1}$ and $\Phi_z(6,6)=0$ over the integers. For the derivative assertion, approach the cusp $0$ along $\tau\to0$ on the imaginary axis. Then $Z(p\tau)-6=O((Z(\tau)-6)^{1/p})$ in absolute value by the simple cusp zero, while $Z(\tau/p)-6=O((Z(\tau)-6)^p)$. All other factors at $Y=6$ stay bounded. This also gives $N(6)\equiv0\bmod p$. Differentiating $N$ shows
\[
 C_0(6)=N'(6)\equiv -(6^p-6)/p\pmod p .
\]
Indeed $\Phi_{zY}(6,6)\equiv-1$ and $\Phi_Y(6,6^p)\equiv0\bmod p$.

On the other hand $-G(6)$ modulo $p$ is the evaluation at $(1,1)$ of $\Lambda((Q-6)^{p-1}T)$, by the binomial theorem. For any Laurent polynomial $B$ this evaluation of $\Lambda B$ is
\[
 [s^{p-1}t^{p-1}]\frac{B(1+s,1+t)}{(1+s)(1+t)}
\]
in characteristic $p$, as is seen on monomials by reducing exponents modulo $p$. Since $Q(1+s,1+t)-6$ has order two, only the constant term of $T$ in these coordinates contributes. The same evaluation without $T$ equals $F(6)$. Thus $-G(6)=F(6)(6^p-6)/p$ in the field. We obtain $C=C_0$. The second assertion follows by Taylor expansion in \eqref{twodig86}.
\end{proof}

\section{The determinant as a norm}\label{norm86}
Let $B_0=b_{p-1}$. We first evaluate $H_0(0)$. For $s\ge2$, extracting $[z^{-p^s}]$ in \eqref{twodig86} gives
\[
 b_{p^s-1}\equiv H_0(0)b_{p^{s-1}-1}\pmod{p^2}.
\]
Indeed only degrees zero and $p$ of $G$ can intervene. The first vanishes modulo $p$ and the latter meets a derivative coefficient divisible by $p$.

For completeness we specify the geometric input used here. For the smooth plane cubic $P_0=0$ of Section~\ref{diag}, let $T_p$ be its Frobenius trace. The hypersurface congruence of Stienstra \cite[Theorem~0.1 and Remark~0.5]{St86}, in the form \cite[\S5, equations (19)--(20)]{Vl86}, gives for all sufficiently large $s$
\[
 b_{p^s-1}-T_p b_{p^{s-1}-1}+p b_{p^{s-2}-1}\equiv0\pmod{p^{s-c}}
\]
with $c$ fixed. The cubic is smooth in characteristic zero and modulo $p$ by its diagonal form. Its Newton polygon has just one interior lattice point $(1,1,1)$ in its affine span. The matrix coefficient of order $m$ in that result is exactly $[(XYZ)^{m-1}]P_0^{m-1}=b_{m-1}$, and the middle polynomial is $1-T_p z+p z^2$. These coefficients at $m=p^s$ are units by $B_0\equiv2x$ and the recurrence above. Choose $s\ge\max(3,c+2)$ sufficiently large, substitute the two consecutive coefficient relations and divide by the unit $b_{p^{s-2}-1}$. Hence $H_0(0)^2-T_pH_0(0)+p\equiv0\bmod p^2$. In particular $T_p\equiv B_0\equiv2x\bmod p$. The trace is even, since interchanging $X,Y$ fixes the point $[1:-1:0]$ and the three points with $X=Y$, as $P_0(X,X,Z)=2X(X^2+XZ+Z^2)$. Hasse's bound gives $|T_p-2x|\le4\sqrt p<2p$. Therefore $T_p=2x$ and
\begin{equation}\label{unit86}
 H_0(0)\equiv2x-p/(2x)\pmod{p^2}.
\end{equation}

We now evaluate a norm in two ways. For $q=w^p$ use the Laurent series extension in $w$ over that in $q$, with coefficients modulo $p^2$. For $E=M$ or $Z-6$ the product definition of $\eta$ gives
\[
 \prod_{i=0}^{p-1} E(\zeta^i w)=E(q)^{p+1}/E(q^p).
\]
Indeed each factor $1-w^n$ gives $1-q^n$ if $p\nmid n$, and $(1-q^{n/p})^p$ otherwise. The levels $1,2,3,6$ are prime to $p$ and the leading monomials have integral exponent. One can first compute the norm over characteristic zero and then reduce. With $z=Z(q)$ and $t=Z(w)$ this yields
\begin{equation}\label{normeq86}
 \operatorname{Norm}\big((1-t/6)H_0(t)\big)
 \equiv H_0(z)\frac{(z-6)^{p+1}}{(-6)^p(z^p+pG(z)/F(z)-6)}\pmod{p^2}.
\end{equation}

We justify specializing this identity at $z=0$. Over $\Fp((q))$ the element $t$ has degree $p$ since $t^p=z$ has valuation $-1$. Hence the powers through $t^{p-1}$ form a basis also modulo $p^2$ by reduction of their determinant. Write $C_z(T)$ for the remainder of $G(T)F(T)^{p-1}/F(z)$ on division by $T^p-z$. By Lemma~\ref{liftlemma86} the defining relation is
\[
 t^p=z-pC_z(t)\pmod{p^2}.
\]
Indeed $F(t)^p=F(z)$ modulo $p$. Thus the left side of \eqref{normeq86} is the determinant of multiplication in this monic polynomial quotient. Both sides are rational in $z$, regular at zero since $F(0)$ is a unit. Their equality as series implies equality as rational functions, by the pole of $Z(q)$ and reduction modulo $p$ in each digit. At $z=0$ the right side is $H_0(0)$ since $G(0)\equiv0\bmod p$. The defining relation there is
\[
 t^p=pD(t),\qquad D(T)=U(T)/F(T)\bmod (p,T^p),\qquad D(0)=0 .
\]

Put $g(T)=(1-T/6)H_0(T)$. At zero the matrix of multiplication by $t$ is $J+pE$ where $J$ is the shift modulo $T^p$ and $E$ takes the coefficient of $T^{p-1}$ and multiplies it by $D(T)$. By first variation of the determinant,
\[
 \det g(J+pE)=g(0)^p
 \left(1+p[T^{p-1}]D(T)\frac{g'(T)}{g(T)}\right)\pmod{p^2}.
\]
Indeed the first variation in the trace moves each occurrence of $E$ to the front by cyclicity, giving $\operatorname{tr}(E g'(J)/g(J))$, the indicated coefficient.

Now return to the shifted moments $v_i=b_i-b_{i+1}/6$. In $\Fp[T]/(T^p)$ put
\[
 W=\sum_{i=0}^{p-1} v_{p-1-i}T^i,\quad
 W^{-1}=\sum_{i=0}^{p-1}d_iT^i.
\]
Then $W=g$ in this ring since $p\mid b_p$. Moreover $D W=(1-T/6)U$, with zero constant coefficient and coefficient $v_{2p-1-i}/p$ for $1\le i<p$. As differentiation preserves the ideal $(T^p)$ in characteristic $p$, the preceding norm equals
\[
 B_0^p\left(1-p[T^{p-1}](D W)(W^{-1})'\right)
 \equiv B_0^p\left(1-\sum_{i=1}^{p-1} i d_i v_{p-1+i}\right)\pmod{p^2}.
\]
This is precisely $\epsilon H(p-1)$. To check this directly, reverse the columns of the shifted Hankel matrix, at cost $\epsilon$. Its upper triangular part has inverse diagonals $d_i$ modulo $p$ and determinant $v_{p-1}^p\equiv B_0^p\bmod p^2$. The strictly lower part is divisible by $p$. In the first-order trace, its $i$th subdiagonal occurs $p-i$ times. This gives the displayed expression. Combining \eqref{unit86} and \eqref{normeq86} proves
\[
 H(p-1)\equiv\epsilon\left(2x-\frac p{2x}\right)\pmod{p^2}.
\]
Together with Theorems~\ref{A} and~\ref{B} this completes all clauses of Sun's Conjecture~80.

\section{The signed trinomial transform}\label{sun81}
\begin{proof}[Proof of Theorem~\ref{D}]
In this section use the triangular Laurent polynomial
\[
 Q=u+y+(uy)^{-1},\qquad b_n=\CT Q^n .
\]
Then $b_{3j}=\alpha_j$ and the other moments vanish. As $w_n=\CT(3-Q)^n$, a triangular change with determinant $\pm1$ gives $W(n)=\det(b_{i+j})_{0\le i,j\le n}$. For $m\ge0$ put
\[
 D_m=\det(\alpha_{i+j})_{0\le i,j<m},\qquad
 E_m=\det(\alpha_{i+j+1})_{0\le i,j<m}.
\]
Empty determinants are one. Group the two indices by residue class modulo three. Class zero pairs with itself, and the other two classes pair with each other. Unequal sizes in this last pair give a kernel. Equal sizes $r$ give the sign $(-1)^r$ on exchanging the two column blocks. Consequently
\[
 W(3m)=(-1)^mD_{m+1}E_m^2,\quad W(3m+1)=0,\quad
 W(3m+2)=(-1)^{m+1}D_{m+1}E_{m+1}^2.
\]
The moments $\alpha_j$ are those of $27XY$ with independent beta variables of parameters $(1/3,2/3)$ and $(2/3,1/3)$, by the ratio of successive moments. The measure and its multiple by the coordinate are positive with infinite support, proving positivity of both minors.

For $j>0$ the multinomial $\alpha_j$ counts ordered partitions into three nonempty parts of size $j$, so $6\mid\alpha_j$. With $s$ the binary digit sum, $v_2(\alpha_j)=3s(j)-s(3j)\ge s(j)$, with valuation one precisely at powers of two. Thus $\alpha_j/6\equiv C_{j-1}\bmod2$ since $v_2(C_{j-1})=s(j)-1$. Factor six from all rows of $E_m$ and all but the first row of $D_{m+1}$. In the latter determinant expand in the first row modulo two. The two remaining determinants modulo two are the Catalan determinants with entries $C_{i+j}$ and $C_{i+j+1}$. Both equal one over the integers. Indeed a nonnegative walk with steps $\pm1$ from zero back to zero of length $2(i+j)$ can be cut at step $2i$. Grouping by the intermediate height $2k$ gives the factorization $LL^t$ with $L_{ik}$ the prefix count. This matrix is unit lower triangular. The same argument cutting after $2i+1$ steps at height $2k+1$ works for $C_{i+j+1}$. This proves the all-size assertions.

\smallskip\noindent\textit{The modular parameter.}
For the remaining assertion assume $p=3h+1$. We use the constructions of Sections~\ref{split}--\ref{norm86} with new data
\[
 A(z)=z^3-27,\quad R(z)=\sum_{j\ge0}\alpha_j z^{-1-3j},
 \quad Z-3=\frac{\eta(\tau)^3}{\eta(9\tau)^3},\quad
 M=\frac{\eta(9\tau)^3}{\eta(3\tau)} .
\]
The differential equation $(AR')'+zR=0$ follows from $(3j)^2\alpha_j=27(3j-2)(3j-1)\alpha_{j-1}$. More generally the Laurent recursion for the coefficients of $z^{-1-n}$ is $n^2 b_n=27(n-2)(n-1)b_{n-3}$ for $n>0$, taking negative indices to be zero.

For $\Gamma_0(9)$ the cusps are $0,1/3,2/3,\infty$. The order matrix in this order, with columns for $1,3,9$, is
\[
 \frac1{24}\begin{pmatrix}9&3&1\\1&3&1\\1&3&1\\1&3&9\end{pmatrix}
\]
by \cite[Theorems 1.64--1.65]{Ono86}. Thus $Z$ is a coordinate, and $M$ has weight one with quadratic character and a single simple zero at infinity. The weight-zero quotient $\eta(3\tau)^{12}/\eta(9\tau)^{12}$ has a simple zero at each finite cusp and a triple pole at infinity. Since
\[
 Z=q^{-1}+5q^2+O(q^5),\qquad
 \eta(3\tau)^{12}/\eta(9\tau)^{12}=q^{-3}-12+O(q^3),
\]
their principal parts give $A(Z)=\eta(3\tau)^{12}/\eta(9\tau)^{12}$ by subtraction and comparison of constants. Therefore the three finite cusp values are exactly the roots of $A$. As in Section~\ref{split}, $\delta Z/(A(Z)M^2)$ has no pole and leading term $-1$. The modular function $-\delta^2(1/M)/(AM^3)$ has no finite pole by the identical cusp calculation, and equals $-Z+O(q)$ at infinity since $M=q+O(q^4)$. The Laurent recursion now gives $R(Z)=M$.

\smallskip\noindent\textit{The lift.}
Use $T,\Lambda,e_j,c_j,F,U,V,G,H_0$ as in Section~\ref{lift86}, with the present $Q,b_j$. To see that the support computation still holds, let $\Delta$ be the triangle with vertices $(1,0),(0,1),(-1,-1)$. The interior lattice points of $\Delta$ consist of the origin, and those of $2\Delta$ consist of the origin and the three vertices of $\Delta$, by its three edge inequalities. Since $j<p$ and $p+j<2p$, the sections $\Lambda(Q^j)$ and $\Lambda(Q^jT)$ have exactly the required support bounds. The three vertex coefficients agree by permutation of the monomials of $Q$, and $c_0=0$ by cancellation at the vertices of $p\Delta$. Thus \eqref{twodig86} holds. Here $G(0)=0$ even over the integers, since $2p-1\equiv1\bmod3$. Moreover $F(0)=B=\alpha_h$ is a unit.

We spell out the changes in Lemma~\ref{liftlemma86}. The simplicity and coprimality arguments use only the differential equation and the simple roots of $A$. The differential invariant again equals $A(z^p)$ since it is monic of degree $3p$, has zero derivative and vanishes at all three roots of $A$. The matrices defining $\Phi$ preserve all four cusp classes. Indeed, for a primitive column $(a,c)^t$ with $3\mid c$ and $9\nmid c$, the class is specified by $a(c/3)\bmod3$. Each matrix preserves this residue and the denominator type since $p\equiv1\bmod3$, even after canceling a common factor $p$. The other two denominator types each have one class. Thus the same kernel and integrality argument applies at level nine. In the proof at the cusp zero replace $6$ by $3$, using $Z-3$ as local coordinate. Both the constant term and linear terms of $Q(1+s,1+t)-3$ vanish, so the coefficient argument gives $-G(3)=F(3)(3^p-3)/p$ modulo $p$. This fixes the additive constant as before, and proves both conclusions of Lemma~\ref{liftlemma86} with the present data.

\smallskip\noindent\textit{The norm and its value.}
Only the norm of $M$ is now required. Its product formula over $q=w^p$ gives
\[
 \operatorname{Norm}(H_0(Z(w)))\equiv H_0(Z(q))\pmod{p^2}.
\]
The levels $3,9$ are prime to $p$. As in Section~\ref{norm86}, the monic relation allows evaluation at $z=0$ since $B$ is a unit. The relation is again $t^p=pU(t)/F(t)$ modulo $p^2$, with the quotient truncated modulo $t^p$ in the correction. In the first variation take $g=H_0$ and $v_i=b_i$, so the reversed polynomial is $F$ and its product with the correction $U/F$ is $U$. Hence, for $d_i=[T^i]F(T)^{-1}$ modulo $p$,
\[
 H_0(0)\equiv B^p\left(1-\sum_{i=1}^{p-1}i d_i b_{p-1+i}\right)
 \equiv(-1)^{(p-1)/2}W(p-1)\pmod{p^2},
\]
where the last step reverses the columns as before.

Extracting $[z^{-p^2}]$ in \eqref{twodig86} gives $B H_0(0)\equiv\alpha_{h(p+1)}\bmod p^2$. Write $L_m=\sum_{k=1}^m1/k$. Removing multiples of $p$ and grouping the remaining factors into blocks gives, for $0\le m,r<p$,
\[
 \frac{(pm+r)!}{p^m m!}\equiv ((p-1)!)^m r!(1+pmL_r)\pmod{p^2}.
\]
Each full block contributes $(p-1)!$ modulo $p^2$ since $L_{p-1}\equiv0\bmod p$. Apply the formula with $m=r=p-1$ in the numerator and $m=r=h$ in each denominator. This gives
\[
 H_0(0)\equiv B(1-3ph L_h)\equiv\binom{2h}h\pmod{p^2},
\]
since $B=\binom{2h}h\binom{p-1}h$ and $\binom{p-1}h\equiv1-pL_h\bmod p^2$.

\smallskip\noindent\textit{The sign of the cubic trace.}
Take the cubic character $\psi$ reducing to $z^{2h}$ in a fixed embedding of the Eisenstein integers into $\Zp$, and set $J=\sum_z\psi(z(1-z))$. One has $J\bar J=p$. Indeed, writing the two indices as $uv,v$ with $u\ne0$ and $v\ne0,1$, the sum of $\psi((1-uv)/(1-v))$ over $v$ is $p-2$ for $u=1$ and $-1-\psi(u)$ otherwise. Summation against $\psi(u)$ gives $p$. The map $z\mapsto1/(1-z)$ on $\Fp\setminus\{0,1\}$ has order three and preserves the character value. Its two fixed points have value one. Hence $J\equiv2\bmod3$ in the Eisenstein ring. Thus $2J=x+3y\sqrt{-3}$ with $x\equiv1\bmod3$ and $4p=x^2+27y^2$. The residue here is in the ring modulo the ideal $(3)$. Indeed for a second representation with $x'\equiv1\bmod3$, the element $J'=(x'+3y'\sqrt{-3})/2$ is integral by parity and satisfies $J'\equiv2\bmod3$. The Eisenstein integers are Euclidean for the norm, since every point of the plane has distance less than one from the triangular lattice. Thus $J'$ is an associate of $J$ or $\bar J$. Only the unit one preserves that ring residue among the six units, proving uniqueness of $x$.

Let $t$ run over the $(p-1)$st roots of unity in $\Zp$. Then $\psi(t)=t^{2h}$ on the corresponding residues and
\[
 \psi(1-t)\equiv(1-t)^{2h}\big(1+2h((1-t)^{p-1}-1)\big)\pmod{p^2}.
\]
Indeed the lift of $1-t$ is $(1-t)^p$ to this precision for $t\ne1$, and both sides vanish at $t=1$. Summing against $t^{2h}$ retains only exponents divisible by $3h$. With $C=\binom{2h}h$ we get
\[
 J\equiv(p-1)\left((1-2h)C+4h\binom{5h}h\right)\pmod{p^2}.
\]
Since $5h=p+2h-1$, one has $\binom{5h}h\equiv(C/2)(1+p(L_{2h-1}-L_{h-1}))$. Reflection gives $L_{2h}\equiv L_h\bmod p$, so the latter difference is $1/(2h)\bmod p$. We obtain $J\equiv-C\bmod p^2$. Now $\bar J=p/J\equiv p/x\bmod p^2$, proving $C\equiv p/x-x$ as claimed.
\end{proof}

\section*{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R3} and \path{Reproducibility/R4}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The finite certificate in Lemma~\ref{bits} is included in the proof. The accompanying Python program \texttt{check\_cartier85.py} verifies each successor and checks the three output sequences by simultaneous traversal. The independent program \texttt{check\_moments85.py} forms the moments by binomial sums and checks the congruences by direct determinants and coefficient extraction. Run both under Python 3.11 with assertions enabled. The file \texttt{check\_norm86.py} verifies the differential invariant, the specialization at the cusp, the lifted norm and the split unit root by exact arithmetic at split primes through 103. The program \texttt{check\_sun81.py} carries out the analogous checks at level nine and tests both all-size assertions through order 43. These prime tests are independent of the uniform proof.

The programs \path{trace80.cu} and \path{trace80.py} test the last trace formula of Section~\ref{norm86} by series inversion. Starting with $b_0=1$, $b_1=0$, $b_2=6$, the differential equation of Section~\ref{split} gives
\[
 n^2 b_n=(n-1)\big(nb_{n-1}+24(n-1)b_{n-2}+36(n-2)b_{n-3}\big).
\]
The calculation retains four digits before dividing by $p^2$ at $n=p$ and two thereafter. The GPU run recorded in \path{trace80.json} checked the endpoint, the first digit and the trace correction at all 711 split primes through $12{,}000$ on a GeForce RTX 3050. The independent integer check used binomial sums through 151. The files \path{trace81.cu}, \path{trace81.py} and \path{trace81.json} give a second run over the same primes for Section~\ref{sun81}. With the trinomial recursion they compare the trace with both the binomial and the quadratic-form evaluations. The determinant identities and the evaluations of the norms use no prime bound.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted in the derivations, writing, programming and verification. Independent human review of this research manuscript remains pending.

\end{document}